\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\title{Sharp Numerator-Descent Bounds and Exact Denominator Growth Inequalities\\for Sylvester Greedy Expansions}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
For positive integers $a, b$ with $0 < a < b$, the Fibonacci--Sylvester greedy algorithm expands the rational number $a/b$ into a sum of distinct unit fractions by repeatedly extracting the largest unit fraction $1/q$ not exceeding the current remainder, where $q = \lceil b/a \rceil$, and replacing $(a, b)$ by $(aq - b,\, bq)$. We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with zero Mathlib and no external dependencies) of the exact structural, termination, and extremal properties of this algorithm. Working exclusively over $\mathbb{N}$ via exact cross-multiplied fractional identities, we prove: (1) strict numerator descent $0 \le aq - b < a$ together with exact divisibility characterization $aq - b = 0 \iff a \mid b$; (2) exact single-step and full-sum fractional identities establishing that the unit fractions emitted by \texttt{egyptianGreedy} sum to $a/b$ identically; (3) the exact termination bound $\operatorname{length}(\mathrm{egyptianGreedy}(a,b)) \le a$; (4) exact single-term characterization $\operatorname{length}(\mathrm{egyptianGreedy}(a,b)) = 1 \iff a \mid b$; (5) Sylvester's quadratic denominator growth inequality $q_{i+1} \ge q_i(q_i - 1) + 1$, implying strict monotonicity $q_i < q_{i+1}$ and distinctness of all denominators; and (6) the exact theory of Sylvester's sequence $s_0 = 2$, $s_{n+1} = s_n(s_n - 1) + 1$, including the product identity $s_{n+1} = 1 + \prod_{i=0}^n s_i$, the exact sum identity $\sum_{i=0}^{n-1} 1/s_i = (s_n - 2)/(s_n - 1)$, exact recovery of the greedy expansion of $(s_n - 2)/(s_n - 1)$ as $[s_0, s_1, \dots, s_{n-1}]$, and termwise minimality $s_i \le q_i$ for every proper fraction $0 < a < b$. Every theorem is machine-checked with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction}

An \emph{Egyptian fraction} representation of a positive rational number $a/b$ expresses it as a finite sum of distinct unit fractions,
\[
  \frac{a}{b} = \frac{1}{d_1} + \frac{1}{d_2} + \cdots + \frac{1}{d_k},
  \qquad d_1 < d_2 < \cdots < d_k.
\]
The oldest systematic method for producing such a representation is the greedy algorithm popularized by Fibonacci in \emph{Liber Abaci} (1202) and independently analyzed by Sylvester \cite{Sylvester1880}. At each step, given a positive fraction $a/b$, one selects the smallest positive integer $q$ with $1/q \le a/b$, namely $q = \lceil b/a \rceil$, and recurses on the remainder $a/b - 1/q = (aq - b)/(bq)$.

Despite its simplicity, the Fibonacci--Sylvester greedy algorithm exhibits striking quantitative behavior: its length is bounded above by the initial numerator $a$, yet its denominators grow at least quadratically at every step, producing doubly exponential growth in the worst case. This phenomenon interacts deeply with the arithmetic of unit-fraction representations studied by Erd\H{o}s \cite{Erdos1950} and Graham \cite{Graham1964}, who investigated which rationals admit finite sums of unit fractions with restricted denominators and analyzed the lengths and largest denominators of Egyptian fraction expansions.

In this paper we give a complete, self-contained, and Lean~4.37.1 machine-verified treatment of the exact algebraic and order-theoretic core of the Fibonacci--Sylvester greedy algorithm. Avoiding floating-point approximations, real analysis, and even signed integers, we formalize all rational identities directly over $\mathbb{N}$ via exact cross-multiplication. The standalone Lean~4 package resides in \texttt{anc/} (namespace \texttt{HexagonPapers.Paper19}), builds directly via \texttt{lake build}, and uses only the three standard Lean axioms.

\section{Ceiling Division and the Greedy Step}

\begin{definition}[Ceiling division]
For natural numbers $b, a \in \mathbb{N}$, define
\[
  \operatorname{ceilDiv}(b, a) = \left\lfloor \frac{b + a - 1}{a} \right\rfloor.
\]
\end{definition}

From the Euclidean division identity $a \cdot \lfloor (b + a - 1)/a \rfloor + ((b + a - 1) \bmod a) = b + a - 1$ and the remainder bound $0 \le ((b + a - 1) \bmod a) < a$, we obtain the exact characterization of ceiling division for $a > 0$.

\begin{lemma}[Characterization of ceiling division]
\label{lem:ceildiv}
For all $a, b, q \in \mathbb{N}$ with $a > 0$,
\[
  q = \operatorname{ceilDiv}(b, a) \iff b \le aq < b + a.
\]
Moreover:
\begin{enumerate}
  \item If $b > 0$, then $\operatorname{ceilDiv}(b, a) \ge 1$; if $a < b$, then $\operatorname{ceilDiv}(b, a) \ge 2$.
  \item $a \cdot \operatorname{ceilDiv}(b, a) = b \iff a \mid b$.
  \item For any $m > 0$, $\operatorname{ceilDiv}(mb, ma) = \operatorname{ceilDiv}(b, a)$.
  \item If $b > 0$, then $a \cdot (\operatorname{ceilDiv}(b, a) - 1) < b$.
\end{enumerate}
\end{lemma}

\begin{definition}[Greedy step and rational equivalence]
For $a, b \in \mathbb{N}$, let $q = \operatorname{ceilDiv}(b, a)$ and define the greedy step
\[
  \operatorname{greedyStep}(a, b) = (aq - b,\, bq).
\]
We write $(a, b) \equiv (c, d)$ (formalized as \texttt{fracEq a b c d}) for the cross-multiplied identity $ad = cb$ over $\mathbb{N}$. For a finite list of denominators $D = [d_1, \dots, d_k]$, define its unit-fraction sum $\operatorname{unitFracSum}(D) = (n, m)$ recursively by $\operatorname{unitFracSum}([]) = (0, 1)$ and
\[
  \operatorname{unitFracSum}(d :: D) = (m + dn,\, dm) \quad\text{where }(n, m) = \operatorname{unitFracSum}(D).
\]
\end{definition}

\begin{theorem}[Strict numerator descent and proper-fraction invariant]
\label{thm:descent}
Let $a > 0$ and $b \in \mathbb{N}$, and write $(a', b') = \operatorname{greedyStep}(a, b)$ with $q = \operatorname{ceilDiv}(b, a)$. Then:
\begin{enumerate}
  \item $0 \le a' < a$ (\texttt{greedy\_rem\_num\_lt}).
  \item If $b > 0$, then $b' > 0$ (\texttt{greedy\_rem\_den\_pos}).
  \item If $a < b$, then $a' < b'$ (\texttt{greedy\_rem\_lt\_den}).
  \item $a' = 0 \iff a \mid b$, and hence $a' > 0 \iff a \nmid b$ (\texttt{greedy\_rem\_num\_eq\_zero\_iff}, \texttt{greedy\_rem\_num\_pos\_iff}).
  \item $aq = b + a'$, and cross-multiplied over $\mathbb{N}$,
  \[
    a(qb') = (b' + qa')b,
  \]
  expressing $a/b = 1/q + a'/b'$ exactly (\texttt{greedy\_step\_frac\_identity}).
\end{enumerate}
\end{theorem}

\begin{proof}
Since $b \le aq < b + a$ by Lemma~\ref{lem:ceildiv}, natural-number subtraction gives $aq = b + a'$ and $a' < a$. When $b > 0$, we have $q \ge 1$ so $b' = bq \ge b > 0$; if further $a < b$, then $a' < a < b \le b'$. Part~(4) follows immediately from $a' = 0 \iff aq = b \iff a \mid b$. For part~(5),
\[
  a(qb') = (aq)b' = (b + a')b' = b'b + a'(bq) = (b' + qa')b. \qedhere
\]
\end{proof}

\section{The Greedy Algorithm, Correctness, and Termination}

Because Theorem~\ref{thm:descent}(1) guarantees $a' < a$, the recursive definition
\[
  \operatorname{egyptianGreedy}(a, b) =
  \begin{cases}
    [] & \text{if } a = 0 \text{ or } b = 0, \\
    q :: \operatorname{egyptianGreedy}(aq - b,\, bq) & \text{otherwise, where } q = \operatorname{ceilDiv}(b, a),
  \end{cases}
\]
terminates structurally on the measure $a \in \mathbb{N}$ without any auxiliary fuel parameter.

\begin{theorem}[Scale invariance]
\label{thm:scale}
For all $m, a, b \in \mathbb{N}$ with $m > 0$,
\[
  \operatorname{egyptianGreedy}(ma, mb) = \operatorname{egyptianGreedy}(a, b).
\]
\end{theorem}

\begin{theorem}[Exact unit-fraction sum identity]
\label{thm:sum}
For all $a, b \in \mathbb{N}$ with $b > 0$, let $(n, m) = \operatorname{unitFracSum}(\operatorname{egyptianGreedy}(a, b))$. Then $m > 0$ and
\[
  nb = am.
\]
Moreover, every denominator $d$ in $\operatorname{egyptianGreedy}(a, b)$ satisfies $d > 0$, and if $0 < a < b$ then $d \ge 2$.
\end{theorem}

\begin{proof}
We proceed by strong induction on $a$. If $a = 0$, the output list is empty with sum $(0, 1)$, and $0 \cdot b = 0 \cdot 1$. If $a > 0$, write $q = \operatorname{ceilDiv}(b, a)$ and $(a', b') = (aq - b, bq)$. By the induction hypothesis on $a' < a$, the tail sum $(s_1, s_2)$ satisfies $s_2 > 0$ and $s_1 b' = a' s_2$. The total denominator $q s_2$ is positive, and
\[
  ((s_2 + q s_1) b) b'
  = ((s_2 + q s_1) b') b
  = s_2 (b' + q a') b
  = s_2 (a q b')
  = (a q s_2) b'.
\]
Canceling $b' > 0$ yields $(s_2 + q s_1) b = a (q s_2)$.
\end{proof}

\begin{theorem}[Exact termination bound]
\label{thm:length-le}
For all $a, b \in \mathbb{N}$,
\[
  \operatorname{length}(\operatorname{egyptianGreedy}(a, b)) \le a.
\]
\end{theorem}

\begin{proof}
If $a = 0$ or $b = 0$, the length is $0 \le a$. Otherwise, $a' = aq - b \le a - 1$, so by strong induction the length is $1 + \operatorname{length}(\operatorname{egyptianGreedy}(a', b')) \le 1 + a' \le a$.
\end{proof}

\begin{theorem}[Exact unit-fraction termination characterization]
\label{thm:length-one}
For all $a, b \in \mathbb{N}$ with $a > 0$ and $b > 0$,
\[
  \operatorname{length}(\operatorname{egyptianGreedy}(a, b)) = 1 \iff a \mid b.
\]
\end{theorem}

\begin{proof}
Since $a, b > 0$, $\operatorname{egyptianGreedy}(a, b) = q :: \operatorname{egyptianGreedy}(a', b')$ with $b' > 0$. Its length is $1$ if and only if the tail is empty, which holds if and only if $a' = 0$ (since any pair with both coordinates positive yields a nonempty list). By Theorem~\ref{thm:descent}(4), $a' = 0 \iff a \mid b$.
\end{proof}

\section{Exact Sylvester Quadratic Denominator Growth}

\begin{theorem}[Sylvester quadratic growth inequality]
\label{thm:growth}
Let $0 < a < b$, set $q_1 = \operatorname{ceilDiv}(b, a)$, and assume the remainder numerator $a_1 = aq_1 - b$ is positive. Let $q_2 = \operatorname{ceilDiv}(bq_1, a_1)$ be the next greedy denominator. Then
\[
  q_2 \ge q_1(q_1 - 1) + 1 = q_1^2 - q_1 + 1.
\]
In particular, since $q_1 \ge 2$, we have the strict inequality $q_1 < q_2$.
\end{theorem}

\begin{proof}
Since $q_1 \ge 2$, we have $q_1 - 1 \ge 1$ and $q_1 \ge 1$. Combining strict numerator descent $a_1 < a$ with Lemma~\ref{lem:ceildiv}(4) gives
\[
  a_1 (q_1 - 1) < a (q_1 - 1) < b.
\]
Multiplying both sides by $q_1 > 0$ and applying $b q_1 \le a_1 q_2$ (Lemma~\ref{lem:ceildiv}) yields
\[
  a_1 \bigl(q_1(q_1 - 1)\bigr) < b q_1 \le a_1 q_2.
\]
Canceling $a_1 > 0$ gives $q_1(q_1 - 1) < q_2$, i.e., $q_2 \ge q_1(q_1 - 1) + 1$. Finally, for $q_1 \ge 2$ we have $q_1(q_1 - 1) \ge q_1 \cdot 1 = q_1$, so $q_2 \ge q_1 + 1 > q_1$.
\end{proof}

Define a list $D$ to be a \emph{Sylvester chain} (\texttt{SylvesterChain D}) if every pair of consecutive entries $(q_1, q_2)$ satisfies $q_1(q_1 - 1) + 1 \le q_2$.

\begin{corollary}[Strict monotonicity and distinctness]
\label{cor:nodup}
For every proper positive fraction $0 < a < b$, the output list $D = \operatorname{egyptianGreedy}(a, b)$ is a Sylvester chain. Consequently, $D$ is strictly increasing (\texttt{Pairwise (· < ·)}) and all its denominators are pairwise distinct (\texttt{Nodup}).
\end{corollary}

\section{Sylvester's Sequence and Termwise Optimality}

\begin{definition}[Sylvester's sequence]
Define \emph{Sylvester's sequence} $(s_n)_{n \ge 0}$ and its partial products $(P_n)_{n \ge 0}$ recursively by
\[
  s_0 = 2, \qquad s_{n+1} = s_n(s_n - 1) + 1, \qquad P_n = \prod_{i=0}^{n} s_i.
\]
The first six terms are $s_0 = 2$, $s_1 = 3$, $s_2 = 7$, $s_3 = 43$, $s_4 = 1807$, and $s_5 = 3263443$.
\end{definition}

\begin{theorem}[Product identity]
\label{thm:syl-prod}
For every $n \in \mathbb{N}$,
\[
  s_{n+1} = 1 + \prod_{i=0}^{n} s_i, \qquad\text{equivalently}\qquad s_{n+1} - 1 = P_n.
\]
\end{theorem}

\begin{proof}
For $n = 0$, $s_1 = 3 = 1 + 2 = 1 + P_0$. Assuming $s_{k+1} = 1 + P_k$, we have $s_{k+1} - 1 = P_k$, so
\[
  s_{k+2} = s_{k+1}(s_{k+1} - 1) + 1 = s_{k+1} P_k + 1 = 1 + P_{k+1}. \qedhere
\]
\end{proof}

To prove that the greedy algorithm reproduces Sylvester's sequence exactly, we introduce the partial product $R_{k,m} = \prod_{j=k}^{k+m-1} s_j$ (with $R_{k,0} = 1$), which satisfies the telescoping identity $(s_k - 1) R_{k,m} = s_{k+m} - 1$.

\begin{theorem}[Exact greedy expansion of Sylvester fractions]
\label{thm:syl-greedy}
For all $k, m \in \mathbb{N}$,
\[
  \operatorname{egyptianGreedy}\bigl(R_{k,m} - 1,\, (s_k - 1) R_{k,m}\bigr) = [s_k, s_{k+1}, \dots, s_{k+m-1}].
\]
In particular, setting $k = 0$ and $m = n$ gives
\[
  \operatorname{egyptianGreedy}(s_n - 2,\, s_n - 1) = [s_0, s_1, \dots, s_{n-1}],
\]
with exact length $n$, and consequently the exact unit-fraction sum identity
\[
  \sum_{i=0}^{n-1} \frac{1}{s_i} = \frac{s_n - 2}{s_n - 1} = 1 - \frac{1}{s_n - 1}.
\]
\end{theorem}

\begin{proof}
We induct on $m$. For $m = 0$, $R_{k,0} - 1 = 0$ and both sides are empty. For $m + 1$, let $P = s_k - 1 \ge 1$ and $R = R_{k,m+1} = s_k R'$ where $R' = R_{k+1,m} \ge 1$. Then $R \ge s_k \ge 2$. Checking the bounds of Lemma~\ref{lem:ceildiv} with $q = s_k = P + 1$:
\begin{itemize}
  \item $(R - 1)(P + 1) = PR + R - (P + 1) \ge PR$ since $R \ge s_k = P + 1$;
  \item $(R - 1)(P + 1) = PR + (R - 1) - P < PR + (R - 1)$ since $P \ge 1$.
\end{itemize}
Hence $\operatorname{ceilDiv}(PR, R - 1) = s_k$. The remainder numerator and denominator simplify to
\[
  (R - 1) s_k - PR = s_k (R' - 1)
  \qquad\text{and}\qquad
  PR s_k = s_k \bigl((s_{k+1} - 1) R'\bigr).
\]
By scale invariance (Theorem~\ref{thm:scale}) with $m = s_k > 0$, the common factor $s_k$ cancels and the induction hypothesis yields $[s_{k+1}, \dots, s_{k+m}]$. Setting $k = 0$ uses $s_0 - 1 = 1$ and $R_{0,n} = s_n - 1$. The sum identity follows immediately from Theorem~\ref{thm:sum}.
\end{proof}

\begin{theorem}[Termwise minimality and sharpness]
\label{thm:syl-min}
For every proper positive fraction $0 < a < b$ and every index $i < \operatorname{length}(\operatorname{egyptianGreedy}(a, b))$,
\[
  s_i \le \operatorname{egyptianGreedy}(a, b)[i].
\]
Moreover, this lower bound is simultaneously attained at every index $i < n$ by the fraction $a/b = (s_n - 2)/(s_n - 1)$:
\[
  \operatorname{egyptianGreedy}(s_n - 2,\, s_n - 1)[i] = s_i.
\]
\end{theorem}

\begin{proof}
Since $f(q) = q(q - 1) + 1$ is monotone nondecreasing on $\mathbb{N}$ and every element of $D = \operatorname{egyptianGreedy}(a, b)$ satisfies $d \ge 2 = s_0$, induction on $i$ along the Sylvester chain $D$ (Corollary~\ref{cor:nodup}) yields $s_0 \le D[0]$ and $s_{i+1} = f(s_i) \le f(D[i]) \le D[i+1]$. Exact attainment follows directly from Theorem~\ref{thm:syl-greedy}.
\end{proof}

\section{Worked Examples}

Table~\ref{tab:examples} records representative outputs of \texttt{egyptianGreedy}, verified directly via Lean's \texttt{\#eval} kernel evaluator. The fraction $5/121$ illustrates both the sharpness of the numerator-descent bound $\operatorname{length} \le a$ (here $\operatorname{length} = 5 = a$) and the extreme quadratic denominator growth guaranteed by Theorem~\ref{thm:growth}. The fractions $5/6$, $41/42$, and $1805/1806$ correspond to $(s_n - 2)/(s_n - 1)$ for $n = 2, 3, 4$, reproducing exact prefixes of Sylvester's sequence.

\begin{table}[ht]
\centering
\caption{Exact Fibonacci--Sylvester greedy expansions verified via \texttt{\#eval} in Lean~4.37.1.}
\label{tab:examples}
\small
\begin{tabular}{@{}rcll@{}}
\toprule
$a/b$ & Length & Bound $\le a$ & Greedy denominators $\operatorname{egyptianGreedy}(a, b)$ \\
\midrule
$2/3$ & $2$ & $2 \le 2$ & $[2, 6]$ \\
$3/4$ & $2$ & $2 \le 3$ & $[2, 4]$ \\
$4/5$ & $3$ & $3 \le 4$ & $[2, 4, 20]$ \\
$5/6$ & $2$ & $2 \le 5$ & $[2, 3]$ \quad ($= [s_0, s_1]$) \\
$5/7$ & $3$ & $3 \le 5$ & $[2, 5, 70]$ \\
$7/15$ & $3$ & $3 \le 7$ & $[3, 8, 120]$ \\
$41/42$ & $3$ & $3 \le 41$ & $[2, 3, 7]$ \quad ($= [s_0, s_1, s_2]$) \\
$1805/1806$ & $4$ & $4 \le 1805$ & $[2, 3, 7, 43]$ \quad ($= [s_0, s_1, s_2, s_3]$) \\
$3/12$ & $1$ & $1 \le 3$ & $[4]$ \quad ($3 \mid 12$) \\
$5/121$ & $5$ & $5 \le 5$ & $[25, 757, 763309, 873960180913, 1527612795642093418846225]$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification Summary}

The complete formalization in \texttt{anc/Paper19.lean} (namespace \texttt{HexagonPapers.Paper19}) uses zero external libraries and compiles cleanly under \texttt{leanprover/lean4:v4.37.1}. Table~\ref{tab:verification} maps the main mathematical results to their Lean~4 identifiers. A global audit confirmed zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom \texttt{axiom} declarations; every theorem depends solely on the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\begin{table}[ht]
\centering
\caption{Summary of verified Lean~4.37.1 theorems in \texttt{HexagonPapers.Paper19}.}
\label{tab:verification}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical result & Lean~4 theorem name \\
\midrule
Strict numerator descent $0 \le a' < a$ & \texttt{greedy\_rem\_num\_lt} \\
Exact single-step identity $a/b = 1/q + a'/b'$ & \texttt{greedy\_step\_frac\_identity} \\
Scale invariance of greedy expansion & \texttt{egyptianGreedy\_scale} \\
Exact sum of unit fractions equals $a/b$ & \texttt{egyptianGreedy\_sum\_eq} \\
Exact termination bound $\operatorname{length} \le a$ & \texttt{egyptianGreedy\_length\_le} \\
Unit-fraction characterization $\operatorname{length} = 1 \iff a \mid b$ & \texttt{egyptianGreedy\_length\_one\_iff} \\
Sylvester quadratic growth $q_{i+1} \ge q_i(q_i - 1) + 1$ & \texttt{sylvester\_growth\_step} \\
Adjacent chain property & \texttt{egyptianGreedy\_sylvesterChain} \\
Strict monotonicity $q_i < q_{i+1}$ & \texttt{egyptianGreedy\_pairwise\_lt} \\
Distinctness of denominators & \texttt{egyptianGreedy\_nodup} \\
Sylvester product identity $s_{n+1} = 1 + \prod_{i=0}^n s_i$ & \texttt{syl\_eq\_prod\_succ} \\
Exact greedy expansion of $(s_n - 2)/(s_n - 1)$ & \texttt{egyptianGreedy\_syl} \\
Exact Sylvester sum $\sum_{i=0}^{n-1} 1/s_i = (s_n - 2)/(s_n - 1)$ & \texttt{syl\_unitFracSum\_eq} \\
Length of Sylvester expansion equals $n$ & \texttt{egyptianGreedy\_syl\_length} \\
Termwise minimality $s_i \le q_i$ & \texttt{syl\_termwise\_minimal} \\
Simultaneous attainment at $(s_n - 2)/(s_n - 1)$ & \texttt{syl\_termwise\_attained} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}